\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\hypersetup{pdftitle={Sharp Square-Root Bounds for Dense Cosine Sums},
  pdfauthor={Kerem Kat}}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\title{Sharp Square-Root Bounds for Dense Cosine Sums}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Among cosine sums with $m$ distinct positive integer frequencies in
$[1,Rm]$, how small can the magnitude of the minimum be?
We determine its order for every fixed $1\le R\le25/3$.
The order changes from linear to square-root at $R=2$.
The new lower bound is $10^{-8}\sqrt m$ throughout
$2\le R\le25/3$. We represent a variance of smoothed Fourier
coefficients as a mixture of squared autocorrelations and bound their
concentration by separating the two parities of a Fourier series.
At $R=2$ a direct convolution argument gives the stronger lower
bound $0.258417\sqrt m-O(m^{3/8})$.
For arbitrary $R$ we obtain $m^{1/3}/(8R^{2/3})$.
For each sufficiently large fixed $R$ we also construct examples
of every sufficiently large cardinality with minimum of magnitude
$O(R^{-1/4}\sqrt{m\log R})$.
\end{abstract}

\medskip
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 42A05. Secondary 11B30, 42A82.

\noindent\textbf{Keywords.}
Chowla's cosine problem, nonnegative trigonometric polynomials,
autocorrelation, additive structure, discrepancy.

\tableofcontents

\section{Introduction}
For a nonempty finite set \(A\) of positive integers put
\[
 m=|A|,\qquad D=\max A,\qquad f_A(x)=\sum_{a\in A}\cos(ax),
 \qquad K=K(A)=-\min_x f_A(x).
\]
Chowla's question \cite{Chowla} asks for a square-root lower bound on
\(K\) with an absolute constant. The prime-square examples of
\cite[Theorem~1]{PrimeSquare} have \(K=o(\sqrt m)\) along a sequence.
What survives if the frequencies must fit in an interval of length
proportional to their number? For real \(R\ge1\) define
\[
 L_R(m)=\min\{K(A): |A|=m,\ D\le Rm\}.
\]

\begin{theorem}[Change of extremal order at half density]\label{thm:orders}
For every positive integer \(m\),
\[
 L_R(m)\asymp_R m\quad(1\le R<2),\qquad
 10^{-8}\sqrt m\le L_R(m)\le C\sqrt m\quad(2\le R\le25/3)
\]
with \(C\) absolute.
\end{theorem}

The linear range follows from Kolountzakis
\cite[Theorem~2]{Kolountzakis}, who proves \(K\gg\varepsilon^2m\)
for \(D\le(2-\varepsilon)m\), \(\varepsilon>3/m\).
The same paper records examples giving the upper bound at \(R=2\)
for every \(m\). The lower bound starting at \(R=2\) is the main
point of Theorem~\ref{thm:orders}. Bu et al.\
\cite[Proposition~9.7 and Remark~9.8(iii)]{BuEtAl} obtain a quarter
power at fixed ratio and ask about square-root order for dense sets.
It remains to determine whether \(L_R(m)\gg_R\sqrt m\) holds
for every fixed \(R>25/3\).

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/public/figures/density-regimes.png}
\caption{Bounds for \(L_R(m)\) with \(R\) fixed and \(m\) growing,
from Theorems~\ref{thm:orders} and~\ref{thm:two-step}.
The example at \(R=2\) remains admissible for larger \(R\).
The right endpoint \(25/3\) marks the reach of the proof.
Whether square-root order persists beyond it is open.}
\label{fig:regimes}
\end{figure}

\paragraph{The unrestricted problem.}
Without a restriction on \(D\), Jin, Milojevi\'c, Tomon and Zhang
\cite[Theorem~1.1]{JMTZ} obtain \(K\ge m^{1/10-o(1)}\) by a graph
eigenvalue argument. Bedert \cite[Theorem~1.1]{Bedert} obtains
\(K\ge m^{1/5-o(1)}\) by studying additive relations among the
frequencies.

Shankar \cite[Theorem~1.1]{QuarterPower} proves
\(m\ll K^4\log(2+K)\) without a density hypothesis, and Correia
\cite[Theorem~1]{Correia} gives a log-free quarter power.

\paragraph{What density adds.}
Theorem~\ref{thm:two-step} gives \(K\ge m/(8D^{2/3})\), hence a
cube root at every fixed ratio. Its proof uses two arcs whose widths
are controlled by \(D\).

For \(D\le Rm\) we have \(K\gg_{R,C}\sqrt m\) if some nonzero shift
of \(A\cup(-A)\) loses at most \(C\sqrt m\) elements
(Theorem~\ref{thm:variance-approximate-period}).
If \(A\cup(-A)\) occupies a fraction \(1/2+\delta\) or more of a
proper progression \(B\) of rank \(d\), then
\(K\gg_{d,\delta}\sqrt{|B|}\) for fixed \(\delta>0\)
(Theorem~\ref{thm:secondary-gap-majority}).

At the opposite extreme Theorem~\ref{thm:hull-upper} gives
\(L_R(m)\ll R^{-1/4}\sqrt{m\log R}\) for each sufficiently large
fixed \(R\) once \(m\ge m_0(R)\). We shorten the cutoff in
\cite{PrimeSquare} and vary a dilation parameter to match the mass
before rounding. This controls the dependence of any possible
square-root lower bound on \(R\). It leaves the optimal dependence
undetermined.

\paragraph{Proof strategy and conventions.}
Integrals on the circle use \(d\mu(x)=dx/(2\pi)\), Fourier coefficients
use \(e^{-ijx}\), and circle convolution uses the same probability
measure. We write
\[
 S=A\cup(-A),\quad N=2m,\quad F=2f_A,\quad \kappa=2K,\quad
 G=\kappa+F\ge0 .
\]

To see where the threshold comes from, first consider an ideal
Bernoulli variable of mean \(P\le1/2\). Its variance \(v=P(1-P)\)
determines the mean by
\[
 2P=1-\sqrt{1-4v}.
\]
We sample weighted translates of the Fourier coefficients of \(G\).
Apart from \(\widehat G(0)=\kappa\), these coefficients are Boolean.
The resulting means \(P_j\) nearly preserve the total mass \(2m\),
and the variances \(v_j\) nearly satisfy the Bernoulli identity.
Why should we use the smaller root? Positivity forces both sequences
to attain their maxima at zero. If \(P_0\) were appreciably above
\(1/2\), the means would pass close to \(1/2\) on their way to zero,
giving a larger variance away from the origin.

The main estimate controls the sum after inversion. Suppressing the
smoothing errors for the moment, a small value of \(K\) would force
\[
 4m\ \approx\ 2\sum_j P_j
 \ \approx\ \sum_j\bigl(1-\sqrt{1-v_j/M}\bigr)
 \ \lesssim\ 0.47990D,
\]
where \(M\) is just above \(1/4\). But \(4m/D\ge0.48\) when
\(D\le25m/3\). The gap of \(0.00010\) must cover every error.

Sections~\ref{sec:positive} and~\ref{sec:concentration} give the positive
decomposition and concentration estimates needed for the inversion.
The other bounds use separate arguments, as shown in \Cref{tab:proofs}.

\begin{table}[htbp]
\centering
\caption{Proofs of the main bounds for \(K\).}\label{tab:proofs}
\small
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule
Bound & Proof & Main ingredients \\
\midrule
Square root through \(25/3\) & \Cref{sec:variance} & Variance inversion and smoothing \\
Cube root for fixed \(R\) & \Cref{sec:transitions} & Two transition arcs \\
Near half density & \Cref{sec:window-convolution} & Convolution on a short interval \\
Upper bound for large \(R\) & \Cref{sec:hull-upper} & Dilation and discrepancy rounding \\
\bottomrule
\end{tabularx}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:orders}]
For the linear range apply the cited bound with \(\varepsilon=2-R\).
The finitely many smaller sizes are covered by \(K>0\), since \(f_A\)
is nonconstant of mean zero. Always \(K\le m\). The square-root lower
bound follows from Theorem~\ref{thm:variance} below.

For the matching upper bound we use Kolountzakis's rounding of the
Fej\'er kernel \cite[pp.~161--162]{KolountzakisRounding}. Rounding in
complementary pairs gives exactly \(m\) frequencies.
Write \(F_j(x)=j^{-1}|\sum_{r=0}^{j-1}e^{irx}|^2\).
Set \(q=2m+1\), \(p_k=1-k/q\) for \(1\le k<q\), and \(M=8q\).
Round \(p_1,\ldots,p_m\) to \(u_k\in\{0,1\}\) and put
\(u_{q-k}=1-u_k\). Use Spencer's fractional rounding
\cite[Corollary~8]{Spencer} with the \(M\) linear forms whose entries
are \((\cos(kx)-\cos((q-k)x))/2\) at \(x=2\pi j/M\),
\(0\le j<M\), padding by zero columns to a square matrix.
This makes \(E(x)=\sum_{k=1}^{q-1}(u_k-p_k)\cos(kx)\)
of size \(O(\sqrt M)\) throughout the grid.

In fact \(E\) equals its discrete convolution on this grid with
\(2F_{2q}-F_q\), evaluated at any real \(x\). The kernel has Fourier
coefficients one for \(|k|\le q\), and averaging the product on the
grid integrates it exactly since its degree is below \(M\).
The grid average of the absolute kernel is at most three by positivity
and unit mean of each Fej\'er kernel, also after translation.
Thus \(\|E\|_\infty\ll\sqrt m\). The selected \(m\) frequencies
lie in \([1,2m]\) and give \(f_A=(F_q-1)/2+E\), as required.
\end{proof}

\section{A positive decomposition of the variance}\label{sec:positive}
Our first task is to smooth the coefficients without losing the
positivity of the underlying polynomial. For the mean, ordinary
convolution will do. For the variance we need a stronger property
of the smoothing law. We seek a decomposition of its covariance
kernel into products of nonnegative functions.

Write \(X_j=\widehat G(j)=\kappa\one_{j=0}+\one_{j\in S}\).
Since \(G\) is nonnegative and positive on an interval, the modulus
of any nonconstant Fourier coefficient is strictly below its mean.
In particular \(\kappa>1\).

\subsection{The smoothing law and the finite window}
We use two parameters. For small \(t\) the typical shift has size \(1/t\),
while \(J\) bounds the number of frequencies added on either side.
We want \(1/t\) much smaller than \(J\), so that the window barely changes
the most probable shifts. For \(t>0\) put
\[
 w(x)=\frac{\cosh((\pi-x)/t)}{\cosh(\pi/t)}\quad (0\le x<2\pi),
 \qquad \omega_k=\widehat w(k)=
 \frac{t\tanh(\pi/t)}{\pi(1+k^2t^2)}.
\]
The coefficient formula follows by integration and
\(\sum_k\omega_k=w(0)=1\).  Write \(\mathbb E\) for expectation in
\(k\) with probabilities \(\omega_k\). For an integer \(J\ge2\) take
\[
 \begin{gathered}
 z_l=\sqrt{\frac{2}{J+1}}\sin\frac{(l+1)\pi}{J+1}\quad(0\le l<J),\\
 W_J(x)=\left|\sum_l z_l e^{ilx}\right|^2,\qquad
 a_k=\widehat W_J(k)=\sum_l z_l z_{l+k},
 \end{gathered}
\]
extending \(z\) by zero. The sine square sum gives \(a_0=1\).
The superlevel sets of \(z\) are nested intervals with common center
\((J-1)/2\), so integrating their overlap counts shows that \(a_k\)
decreases weakly with \(|k|\). The sine recurrence gives
\(a_1=\cos(\pi/(J+1))\). By telescoping translates of \(z\),
\[
 1-a_k=\tfrac12\sum_l|z_{l+k}-z_l|^2
 \le k^2(1-a_1)\le \frac{\pi^2 k^2}{2J^2}.
\]
Define
\[
 P_j=\mathbb E[a_k X_{j-k}],\qquad
 v_j=\operatorname{Var}(a_k X_{j-k}),\qquad n=D+J.
\]
Both vanish for \(|j|\ge n\). Also \(0\le P_j\le P_0\), since the
\(P_j\) are the Fourier coefficients of \(G(w*W_J)\ge0\) and each
summand defining \(P_j\) is nonnegative.

\begin{lemma}[Positive decomposition]\label{lem:positive-variance}
There are nonnegative trigonometric polynomials \(U_s\) of degree
less than \(n\), indexed by \(s>0\), such that
\[
 v_j=\int_0^\infty|\widehat U_s(j)|^2\,ds .
\]
In particular \(v_j\le v_0\) for every \(j\).
\end{lemma}
\begin{proof}
For \(0\le x<2\pi\), \(s>0\), put
\[
 B(x)=\frac{\sinh((2\pi-x)/t)}{\cosh(\pi/t)},\qquad
 r(x)=\frac{\sinh(x/t)}{\sinh((2\pi-x)/t)},\qquad
 b_s(x)=B(x)\one_{s\le r(x)} .
\]
The addition formula for \(\cosh\) gives
\[
 w(x-y)-w(x)w(y)=B(x)B(y)\min(r(x),r(y))
 =\int_0^\infty b_s(x)b_s(y)\,ds.
\]
For \(x\le y\) the numerator is
\(\sinh(x/t)\sinh((2\pi-y)/t)\) over \(\cosh^2(\pi/t)\).
The diagonal is bounded by one, so Fourier integration is justified
by Cauchy--Schwarz and Fubini. Taking coefficients in \(x,-y\) gives
\[
 \int_0^\infty\widehat b_s(k)\overline{\widehat b_s(l)}\,ds
 =\one_{k=l}\omega_k-\omega_k\omega_l .
\]
Set \(U_s=G(W_J*b_s)\). Both factors are nonnegative and the
degree is at most \(D+J-1\). Since
\(\widehat U_s(j)=\sum_k X_{j-k}a_k\widehat b_s(k)\),
integrating its squared modulus gives
\[
 \sum_k\omega_k a_k^2 X_{j-k}^2
 -\left(\sum_k\omega_k a_k X_{j-k}\right)^2=v_j .
\]
Finally \(|\widehat U_s(j)|\le\widehat U_s(0)\) by positivity.
\end{proof}

\subsection{The quantity to be bounded}
Write \(\Phi(v)=1-\sqrt{1-v}\) for \(0\le v\le1\) and
\(H(u)=\Phi(u^2)\) for \(|u|\le1\). Both functions are convex.
If \(M\ge v_0\) and \(M>0\), the measure
\(\widehat U_s(0)^2\,ds/M\) has total mass \(v_0/M\le1\).
Putting the missing mass at zero, Jensen's inequality gives
\begin{equation}\label{eq:jensen}
 \sum_{|j|<n}\Phi(v_j/M)
 \le \int_0^\infty \frac{\widehat U_s(0)^2}{M}
 \sum_{|j|<n}H\left(\frac{|\widehat U_s(j)|}{\widehat U_s(0)}\right)ds ,
\end{equation}
where we omit the zero polynomials. Thus a bound for one nonnegative
polynomial will control the whole family.

\section{Concentration of autocorrelations}\label{sec:concentration}
By Fej\'er--Riesz, the normalized Fourier coefficients in
\eqref{eq:jensen} are correlations of a unit vector of length \(n\).
We first prove a continuous analogue of the required bound.
Extending a correlation to a function of period two gives two
probability distributions, one on each parity. Separating them
preserves a constraint that would be lost by pooling the coefficients.

\subsection{Addition on a lattice}

For summable probability vectors write \(p\prec P\) if every sum of
the \(k\) largest entries of \(p\) is at most the corresponding sum
for \(P\).

\begin{lemma}[Lattice convolution majorization]\label{lem:lattice}
Suppose \(p,P\) are supported on one parity of \(\Z\),
and \(q,Q\) on a possibly different parity. If \(P,Q\) are symmetric
decreasing in absolute index on their lattices, then
\[
 p\prec P,\quad q\prec Q\quad\Longrightarrow\quad p*q\prec P*Q.
\]
\end{lemma}
\begin{proof}
For two finite ordered sets of real numbers of sizes \(i,j\), the
number of ordered pairs whose sum lies in any \(k\)-point set is at most
\[
 D_k(i,j)=\sum_{r=1}^{\min(i,j)}\min(k,i+j+1-2r).
\]
Indeed, peel the top row and then the rest of the rightmost column
of the addition table, repeating on the remaining rectangle.  Each
chain is strictly increasing.  Consecutive integer intervals attain
the bound with the \(k\) central sums, since each chain then spans an
interval with the same midpoint.  Also \(D_k(i,j)\) is concave in \(i\)
on the nonnegative integers.  The maximum counts triples satisfying
\(a+b-c=0\), so the three sizes are interchangeable by negating sets.
It is thus the sum of the \(i\) largest entries of the convolution
of interval indicators of lengths \(j,k\).

Now decompose \(p\) into nested indicators of its \(i\)
largest entries with weights \(\Delta p_i=p_i^\downarrow-
p_{i+1}^\downarrow\), where the arrow denotes decreasing order.
The top \(k\) mass of \(p*q\) is at most
\(\sum_{i,j}\Delta p_i\Delta q_j D_k(i,j)\).
Summing by parts in \(i\) gives decreasing nonnegative weights
\(D_k(i,j)-D_k(i-1,j)\) against \(p_i^\downarrow\).
Partial summation therefore permits replacement by \(P\), and then
likewise by \(Q\).  Their level intervals have common center zero,
so the bound is attained simultaneously, and the convolution is again
symmetric decreasing on its parity.  All sums follow by nonnegative
summation or truncation since \(D_k(i,j)\le k\min(i,j)\).
\end{proof}

\subsection{The two parity distributions}

\begin{lemma}[Continuous correlation bound]\label{lem:parity}
Let \(g\ge0\) be real, supported on \([0,1]\), with
\(\int g^2=1\).  Its correlation \(h(x)=\int g(s)g(s+x)\,ds\) satisfies
\[
 \int_{-1}^1 H(h(x))\,dx < 0.47990 .
\]
\end{lemma}
\begin{proof}
Extend \(h\) with period two.  Its Fourier series is
\[
 h(x)=\tfrac12\sum_{\ell\in\Z}p_\ell e^{i\pi\ell x},
 \qquad p_\ell=\left|\int_0^1g(s)e^{i\pi\ell s}\,ds\right|^2.
\]
Each parity has mass one by Parseval on \([0,1]\), giving absolute
convergence.  Put \(a=\max(p_0,1/3)\) and
\(b=\max(2\max_{\ell\ {\rm odd}}p_\ell,1/2)\).
The even distribution is majorized by masses \(a,(1-a)/2,(1-a)/2\)
at \(0,\pm2\).  Indeed \(p_0\) is largest by positivity and all
others occur in equal pairs.  Likewise the odd distribution is
majorized by \(b/2\) at each of \(\pm1\) and \((1-b)/2\) at each of
\(\pm3\).

Every even moment of \(h\), with measure \(dx/2\), is the probability
that the corresponding number of independent draws from \(p/2\)
sum to zero.  Condition on their parities.  Lemma~\ref{lem:lattice}, iterated with \(k=1\) at the last step, bounds this
probability by its value for the stated comparators (odd total
parity contributes zero).  As \(H\) has a nonnegative even power
series, the desired integral is bounded above by
\[
 J(a,b)=\int_{-1}^1 H\left(
 \frac{a+(1-a)\cos(2\pi x)+b\cos(\pi x)+(1-b)\cos(3\pi x)}{2}
 \right)dx.
\]
The same argument shows \(J\) increases weakly in each parameter.
It is jointly convex by convexity of \(H\).

The projection of the constant unit vector on the span of
\(e^{\pm i\pi\ell s}\) for odd \(\ell\) has norm
\(\beta=2\sqrt2/(\pi|\ell|)\).  For the orthogonal projections
\(P\) (constants) and \(Q\) (this span), the largest eigenvalue of
\(dP+Q\) is
\((d+1+\sqrt{(d-1)^2+4d\beta^2})/2\), by restricting to the plane
of the constant and its projection.  Taking \(d=1,2\) gives
\[
 a+b\le1.901,\qquad 2a+b\le2.869 .
\]
Raising a parameter to its defining floor preserves these inequalities
since the other is at most one.  Thus monotonicity and convexity
reduce the bound to the three vertices in the table below.

Put \(y=\cos(\pi x/2)\), \(z=y^2\),
\(P_*(z)=1+[4(1-a)-8(1-b)]z+16(1-b)z^2\).
The argument of \(H\) is \(1-(1-z)P_*(z)\), giving
\[
 J=2-\frac4\pi\int_0^1\sqrt{T(y^2)}\,dy,\qquad
 T(z)=P_*(z)(2-(1-z)P_*(z)).
\]
Here are lower polynomials \(L\le\sqrt T\) on \([0,1]\).
The last column is \(34650000\int_0^1 L(y^2)\,dy\).
\[
\begin{array}{ccl r}
a&b&\text{coefficients of }10^4 L\text{ in ascending order}&\\
1&.869&(9980,3473,-4200,13570,-2649)&41378700\\
.968&.933&(9996,4922,-5192,14206,-8477,2784)&41368279\\
.901&1&(9950,5000,1900,-200)&41469450
\end{array}
\]
For a direct sign check, with \(c_j=[z^j]10^8(T-L^2)\), the minima
over \(0\le i\le20\) of
\(\sum_{j=0}^i\binom{20-j}{i-j}c_j\) are respectively
\(399600,79984,997500\). These are the coefficient tests from
\(z=t/(1+t)\) after clearing \((1+t)^{20}\).
The last column and \(\pi<3.1416\) give the assertion.
\end{proof}

\subsection{Passing to finite vectors}
A direct discretization must account for the unbounded derivative of
\(H\) at one. We compare sums of the largest correlations first, then
truncate the derivative only in the last step.

\begin{lemma}[Finite correlation bound]\label{lem:discrete-parity}
For a nonzero nonnegative trigonometric polynomial \(U\) of degree
less than \(n\), set \(u_j=\widehat U(j)/\widehat U(0)\).  Then
\[
 \sum_{|j|<n}\Phi(|u_j|^2)\le .47990 n+4\sqrt n .
\]
\end{lemma}
\begin{proof}
Fej\'er--Riesz gives a factor of length \(n\) and unit Euclidean norm
for \(U/\widehat U(0)\).  Replace the entries by their absolute values
\(z_i\), extending by zero. Then \(|u_j|\le\sum_i z_i z_{i+j}\).
Form \(g_0\) on the line by replacing every superlevel set of \(z\)
of size \(i\) by the centered interval of length \(i\) and integrating
the indicators over levels. Thus \(\int g_0^2=1\) and \(g_0\) has
support of length at most \(n\). Write \(h_0\) for its correlation.

For every set \(E\) of \(k\) lags,
\[
 \sum_{j\in E}|u_j|\le\int_{-k/2}^{k/2}h_0(x)\,dx+1.
\]
Indeed for two levels of sizes \(i,j\), the difference count is at
most \(D_k(i,j)\) by reflection. The corresponding integral of
interval overlaps is
\(\int_0^{\min(i,j)}\min(k,i+j-2t)\,dt\), by slicing the trapezoid
of overlaps horizontally. Its unit-mesh midpoint sum is \(D_k(i,j)\).
Only the subinterval containing the kink can err, by at most one.
Integration in the two levels costs at most \(\|z\|_\infty^2\le1\).

Choosing \(E=\{j:|u_j|>s\}\) now gives
\(\sum_j(|u_j|-s)_+\le \int(h_0-s)_++1\) for \(0\le s\le1\).
Continue \(H\) linearly along its tangent from \(1-1/n\).
The resulting convex function is an integral of these positive parts
against \(H''(s)\,ds\) up to the cutoff, of mass at most \(\sqrt n\).
Restoring \(H\) costs at most \(\sqrt{2/n}\) per lag on the left.
Apply Lemma~\ref{lem:parity} to \(\sqrt n\,g_0(n(x-1/2))\) to finish.
\end{proof}

\section{The square-root bound}\label{sec:variance}

\begin{theorem}[Dense square-root bound]\label{thm:variance}
If \(D\le25m/3\), then \(K\ge 10^{-8}\sqrt m\).
\end{theorem}

Return to the means \(P_j\) and variances \(v_j\) of
Section~\ref{sec:positive}, with \(n=D+J\).
For \(M>0\) with \(M\ge v_0\), Lemma~\ref{lem:discrete-parity}
and \eqref{eq:jensen} give
\begin{equation}\label{eq:variance-upper}
 \sum_{|j|<n}\Phi(v_j/M)\le .47990 n+4\sqrt n .
\end{equation}
To turn this into an upper bound on \(2\sum P_j\), we have to invert
the variance relation near its critical point \(P=1/2\). The derivative
of \(\Phi\) is unbounded at one. Only the shortest lags can approach
this singularity, as the following estimate shows.

\begin{lemma}[Decay at distant lags]\label{lem:lag}
For a nonnegative trigonometric polynomial \(U\) of degree less than
\(n\), let \(0<|j|<n\) and \(d=\lceil n/|j|\rceil\). Then
\[
 |\widehat U(j)|\le\cos(\pi/(d+1))\,\widehat U(0).
\]
\end{lemma}
\begin{proof}
Take the absolute values of the coefficients of a length \(n\)
Fej\'er--Riesz factor. The correlation at lag \(|j|\) is bounded by
the sum of products of consecutive entries on each residue class
modulo \(|j|\). On a class of length \(l\le d\), the associated
matrix has \(1/2\) on the two adjacent diagonals and zero elsewhere.
Its sine eigenvectors give largest eigenvalue \(\cos(\pi/(l+1))\).
\end{proof}

\subsection{Inverting the variance relation}
For the rest of the section put
\[
 \delta=.71\cdot10^{-6},\quad \eta=1.04\cdot10^{-6},\quad
 \epsilon=4(\delta+\eta)=7\cdot10^{-6},\quad M=1/4+\delta .
\]
The two tolerances bound the errors from the exceptional coefficient
and the finite window, respectively. Their sizes allow a loss of
\(9\epsilon=0.000063\) in the coefficient of \(n\) in
\eqref{eq:variance-upper}.

\begin{lemma}[Recovery of the mean]\label{lem:recover}
Suppose \(n\ge10^6\) and, for all \(j\),
\[
 -\eta\le v_j-P_j(1-P_j)\le\delta,\qquad
 |P_{j+1}-P_j|\le2\delta.
\]
Then \(v_0\le M\) and
\[
 2\sum_j P_j\le\sum_{|j|<n}\Phi(v_j/M)+9\epsilon n .
\]
\end{lemma}
\begin{proof}
The first assertion follows from \(P_0(1-P_0)\le1/4\).
If \(P_0>1/2\), some \(P_j\) is within \(2\delta\) of \(1/2\)
since \(P_n=0\). Then \(v_0\ge v_j\ge1/4-4\delta^2-\eta\).
In either case
\[
 2P_j-1\le 2P_0-1\le\sqrt{\epsilon+16\delta^2}\le1.002\sqrt\epsilon.
\]
Write \(\tau_j=\sqrt{1-v_j/M}\). Since \(M\ge1/4\),
\(\tau_j^2\le(1-2P_j)^2+\epsilon\). If \(2P_j>1\), this gives
\(\tau_j\le1.42\sqrt\epsilon\). Otherwise
\(\tau_j\le1-2P_j+\sqrt\epsilon\). In both cases
\[
 2P_j-\Phi(v_j/M)=2P_j-1+\tau_j\le2.5\sqrt\epsilon .
\]

We can afford this error only near zero. For \(0<|j|<n\) put
\(r=|j|/n\), \(d=\lceil1/r\rceil\).
Apply Lemma~\ref{lem:lag} to the polynomials of
Lemma~\ref{lem:positive-variance}.
Squaring and integrating over \(s\) shows
\[
 \tau_j\ge\sin(\pi/(d+1))\ge\frac{2}{d+1}\ge\frac{2r}{1+2r}.
\]
For \(r>.75\sqrt\epsilon\) this exceeds \(1.49\sqrt\epsilon\),
so \(2P_j\le1\). Consequently
\[
 2P_j-\Phi(v_j/M)
 \le\frac{\epsilon}{\tau_j+\sqrt{\tau_j^2-\epsilon}}
 \le .6\epsilon\left(1+\frac1{2r}\right).
\]
Set \(b=\lfloor .75\sqrt\epsilon\,n\rfloor\). Then \(b\ge n/600\)
and \(\log(n/b)<6.5\), since the degree ten Taylor sum for
\(\exp(6.5)\) exceeds \(600\). Summing separately at \(|j|\le b\)
and \(b<|j|<n\), using \(\sum_{j=b+1}^{n-1}1/j\le\log(n/b)\), gives
\[
 2\sum_j P_j-\sum_{|j|<n}\Phi(v_j/M)
 \le (2b+1)2.5\sqrt\epsilon+1.2\epsilon n(1+6.5/2)
 \le9\epsilon n .
\]
\end{proof}

\subsection{Choice of scales and completion of the proof}
There are three costs. Extending the support by \(J\) increases
the right side of \eqref{eq:variance-upper}. Cutting off the shifts
loses mass of order at most \(1/(Jt)\). Finally, the coefficient
at zero contributes at most \(\kappa^2t/\pi\) to the second moment.
Thus we take \(J\) to be a small fraction of \(m\), then take \(t\)
to be a large multiple of \(1/m\). The assumed smallness of \(K\)
will keep the third cost within \(\delta\).

\begin{proof}[Proof of Theorem~\ref{thm:variance}]
Suppose \(\kappa<2\cdot10^{-8}\sqrt m\). Then \(m>2.5\cdot10^{15}\).
Choose \(J=\lceil .0006m\rceil\), \(t=5.5\cdot10^9/m\). The bound on
\(1-a_k\), together with \(0\le a_k\le1\), gives by decreasing summation
\[
 1-\mathbb E a_k\le\frac{2}{\pi t}
 \int_0^\infty\min\left(\frac1{x^2},\frac{\pi^2}{2J^2}\right)dx
 =\frac{2\sqrt2}{Jt}<8.58\cdot10^{-7}.
\]
We have \(\kappa^2\omega_0\le\kappa^2 t/\pi<\delta\). Separating
the exceptional coefficient \(X_0=\kappa\) gives
\[
 v_j-P_j(1-P_j)
 =(\kappa^2a_j^2-\kappa a_j)\omega_j
 -\sum_{k\ne j}\omega_k a_k(1-a_k)X_{j-k}.
\]
The first term lies in \([-\omega_0/4,\delta]\) and the subtracted
sum lies in \([0,1-\mathbb E a_k]\). Thus
\(-\eta\le v_j-P_j(1-P_j)\le\delta\), and \(M\ge v_0\).
By unimodality,
\[
 |P_{j+1}-P_j|\le\kappa\sum_k|a_{k+1}\omega_{k+1}-a_k\omega_k|
 =2\kappa\omega_0<2\delta.
\]
Here we used \(\kappa>1\), so \(\kappa\omega_0<\delta\).
We can now apply Lemma~\ref{lem:recover}. Summing the means first in
\(j\) gives \(\sum_jP_j=(2m+\kappa)\mathbb E a_k\).
Finally \(m\le n\le(25/3+.000600001)m\). By \eqref{eq:variance-upper},
\begin{align*}
 4m(1-8.58\cdot10^{-7})
 &\le2(2m+\kappa)\mathbb E a_k=2\sum_j P_j\\
 &\le (.47990+9\epsilon)n+4\sqrt n<3.99999m .
\end{align*}
This contradiction proves \(K\ge10^{-8}\sqrt m\).
\end{proof}

\section{Two transitions on the circle}\label{sec:transitions}

\begin{theorem}[A bound at every density]\label{thm:two-step}
Every nonempty finite set \(A\) of positive integers satisfies
\[
 K\ge\frac{m}{8D^{2/3}} .
\]
\end{theorem}

We use the transition kernel approach of \cite{QuarterPower} and the
threshold test of \cite[Lemma~2.1]{Correia}. The gain comes from the
width of two explicit arcs. Recall \(N=2m\), \(F=2f_A\) and
\(G=\kappa+F\) with \(\kappa=2K>1\). Put \(h=\kappa^2-\kappa\).
Squaring the Fourier coefficients gives \(C=G*G=G+h\).
For \(x\) on the circle define the probability laws
\[
 T_x(dy)=\frac{G(y)G(x-y)}{C(x)}\,d\mu(y),\qquad
 T_x^2(du)=\int T_y(du)\,T_x(dy).
\]
The first transition splits \(x\) as \(y+(x-y)\), with the two
summands weighted by \(G\). The second splits \(y\) in the same way.
The constant \(h\) controls how much these laws can differ. To get
a lower bound on the difference, start at a point of half the peak
height and compare neighborhoods of this point and zero.

\begin{lemma}[Two-arc estimate]\label{lem:two-arcs}
Suppose \(\kappa^2\le N/128\). Choose \(x\) with \(F(x)=N/2\),
which exists by continuity since \(F(0)=N\) and \(F\) has mean zero.
Let \(W(y)=G(x-y)/C(y)\) and \(E=\{y:W(y)>1\}\). Then
\[
 \frac{N^3}{8^3D^2}<C(x)\bigl(T_x(E)-T_x^2(E)\bigr)\le h\kappa .
\]
\end{lemma}
\begin{proof}
Dropping \(G(y)/C(y)\le1\) bounds \(T_x^2(du)\) by
\(G(u)C(x-u)\,d\mu(u)/C(x)\), which exceeds \(T_x(du)\) by
\(hG(u)\,d\mu(u)/C(x)\). Hence for every measurable \(E\),
\(T_x(E)-T_x^2(E)\le h\kappa/C(x)\) by applying this to its complement.

Use the symmetric measure
\[
 dM=\frac{G(y)G(u)G(y-u)}{C(x)}\,d\mu(y)d\mu(u).
\]
Since \(W(y)dM=T_x(dy)T_y(du)\), symmetry gives
\[
 \frac{h\kappa}{C(x)}\ge T_x(E)-T_x^2(E)
 =\int(\one_E(y)-\one_E(u))(W(y)-1)\,dM.
\]
Swap \(y,u\) on the part with \(y\notin E,u\in E\). This gives
\[
 C(x)\bigl(T_x(E)-T_x^2(E)\bigr)=\int_{E\times E^c}
 (W(y)-W(u))G(y)G(u)G(y-u)\,d\mu(y)d\mu(u).
\]
The integrand is nonnegative. Since \(\kappa>1\), the hypothesis
implies \(N>128\) and \(\kappa/N\le1/128\).
Let \(v,w\) be independent uniform variables on \([-.3/D,.3/D]\),
and take \(y=x+v,\ u=-w\) modulo \(2\pi\). Since \(|F'|\le ND\) and
\(|F''|\le ND^2\), we have \(F(v),F(w)\ge .955N\) and
\(.2N\le F(x+v),F(x+w)\le .8N\). Thus \(y\in E\), \(u\notin E\),
and \(G(y)/C(y)\ge .96\). Put \(B(v)=G(x+v)/N\).
Restricting the nonnegative integral to these arcs and using
\(G(u)/C(u)\le1\) gives, with \(\mathcal D=C(x)(T_x(E)-T_x^2(E))\),
\[
 \mathcal D\ge N^3\left(\frac{.3}{\pi D}\right)^2
 \mathbb E[(.96\cdot .955^2-B(v)B(w)) B(v+w)] .
\]
Here \(B(0)\in[.5,.508]\), \(0\le B(v)\le .808\).
Symmetry, \(\mathbb E v^2=.03/D^2\) and Taylor's formula give
\(\mathbb E B(v)\le .523\), \(\mathbb E B(v+w)\ge .47\),
and \(|\mathbb E[v B(v)]|\le .03/D\).
Expanding just the last factor around zero therefore gives
\[
 \mathbb E[B(v)B(w)B(v+w)]
 \le .508\cdot .523^2+2\cdot .03\cdot .523+.03\cdot .808^2.
\]
The expectation in the lower bound is greater than \(.221\).
Since \(\pi^2<10\) and \(.221\cdot .09/10>1/8^3\), the result follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two-step}]
For \(m\le64\) the result follows from \(\kappa>1\).
For \(m>64\) and \(\kappa^2>N/128\) use
\(K>\sqrt m/16\ge m^{1/3}/8\). In the remaining case
Lemma~\ref{lem:two-arcs} gives
\(\kappa^3>h\kappa>N^3/(8^3D^2)\).
Taking cube roots and dividing by two proves the assertion.
\end{proof}

\subsection{Approximate periods and the two-step estimate}

If translation by \(d\) changes few frequencies, most of the
\(L^2\) mass of \(F\) lies near the solutions of \(e^{id\theta}=1\).
We will show that this concentration survives the second transition.
The two-arc estimate then forces a larger minimum in magnitude.

\begin{theorem}[An approximate period]\label{thm:variance-approximate-period}
Keep \(S=A\cup(-A)\), \(N=2m\), \(\kappa=2K\). For every nonzero
integer \(d\), put \(b_d=|S\setminus(S+d)|\). Then
\[
 \kappa\gg (N/D)^{3/2}\frac{N^{3/4}}{\sqrt{b_d}}
\]
with an absolute constant. In particular at fixed hull ratio, a shift
with \(b_d=O(\sqrt N)\) suffices for square-root order as a lower bound.
\end{theorem}

\begin{proof}
Write \(\Delta=b_d/N\). First we show \(\Delta\gg1/\kappa\).
Take \(L=\lceil100\kappa\rceil\) and
\(V(\theta)=|L^{-1}\sum_{j=0}^{L-1}e^{ijd\theta}|^2\).
Since \(2b_d\) is the size of a symmetric difference,
\(b_{jd}\le |j|b_d\), with \(b_0=0\). Expanding \(V\) and using
\(\widehat{F^2}(jd)=N-b_{jd}\) gives
\[
 N(1-L\Delta)\le\int VF^2
 \le\kappa^2/L+\sqrt{(1+\kappa/L)(3N^2/4+\kappa N)}.
\]
Indeed \(\int V=1/L\) and \(\int VF_+\le\int VG\le1+\kappa/L\).
The ordered zero-sum triples in \(S\) number at most \(3m(m-1)\),
since there are at most \(j-1\) ordered representations of the
\(j\)-th smallest member of \(A\) as a sum of two members.
Thus \(\int F_+^3\le3N^2/4+\kappa\int F^2\), giving the upper
bound by Cauchy--Schwarz and \(V\le1\). For \(\kappa\le N/10\)
this is less than \(.94N\). Otherwise \(b_d\ge1\) suffices.

Put \(X=\kappa^2/N\) and \(z=N^2/(8^3D^2)\le1/128\).
We seek \(\Delta\gg z^{3/2}/(\kappa\sqrt X)\).
If \(X\ge c z\) for a sufficiently small absolute \(c>0\), this
follows from the preceding estimate. Otherwise \(X\le1/128\)
and \(m>64\) since \(\kappa>1\). For \(x,E\) as in
Lemma~\ref{lem:two-arcs}, that lemma gives
\(Nz<C(x)(T_x(E)-T_x^2(E))\le h\kappa\). As \(N/2\le C(x)=N/2+\kappa^2\le N\), we have
\[
 z\le T_x(E)-T_x^2(E),\qquad z\le\kappa X .
\]

Write \(p(\theta)=|1-e^{id\theta}|\) and \(B_w=\{\theta:p(\theta)\le w\}\).
The polynomial \((1-e^{id\theta})F(\theta)\) has \(2b_d\) nonzero
coefficients of modulus one, so \(p(x)\le4\Delta\).
For \(0<w\le1\) we claim
\[
 \int_{B_w}G\ll1+\kappa w,\qquad
 N^{-1}\int_{B_w^c}G^2\ll X+\Delta/w .
\]
For the first bound use \(V\) with length \(l=\lfloor1/w\rfloor\)
in place of \(L\). On \(B_w\) the mean of the exponentials differs
from one by at most \((l-1)w/2\), so this kernel is at least \(1/4\).
For the second, average
\(\int(1-\cos(jd\theta))F^2=b_{jd}\le jN\Delta\) over
\(1\le j\le\lceil4/w\rceil\). The mean multiplier is at least
\(1/2\) on \(B_w^c\) by geometric summation. Use \(G^2\le2F^2+2\kappa^2\).

Suppose \(8\Delta\le w_0\le w_1/2\le1/2\).
If \(y\notin B_{w_0}\) then \(x-y\notin B_{w_0/2}\) by
subadditivity of \(p\). Hence Cauchy--Schwarz gives
\(T_x(B_{w_0}^c)\ll X+\Delta/w_0\).
If \(y\in B_{w_0}\) and \(u\notin B_{w_1}\), both \(u,y-u\)
lie outside \(B_{w_1/2}\). In the second transition drop
\(G(y)/C(y)\le1\), apply Cauchy--Schwarz to \(G(u)G(y-u)\),
and use \(x-B_{w_0}\subset B_{2w_0}\). This yields
\[
 T_x^2(B_{w_1}^c)
 \ll X+\Delta/w_0+(X+\Delta/w_1)(1+\kappa w_0).
\]
On \(E^c\cap B_{w_1}\), the excess of the two-step law over the
one-step law is at most \(hG(u)\,d\mu(u)/C(x)\) as above. Thus
\[
 z\le T_x^2(E^c)-T_x(E^c)
 \ll X+\Delta/w_0+(X+\Delta/w_1)(1+\kappa w_0)+X(1+\kappa w_1).
\]
Choose a large absolute \(B\) and set
\(w_0=B\Delta/z,\ w_1=z/(B\kappa X)\).
If \(\Delta\le c' z^{3/2}/(\kappa\sqrt X)\), then
\(w_1\le1/B\) and \(w_0/w_1\le B^2 c'\sqrt{X/z}\), so the
widths are admissible for small enough \(c,c'\).
Now \(\Delta/w_0=X\kappa w_1=z/B\) and
\(\kappa w_0\Delta/w_1\le B^2(c')^2 z\).
Consequently \(1\ll c+1/B+B^2(c')^2\), impossible on choosing
first \(B\) sufficiently large and then \(c,c'\) sufficiently small.
\end{proof}

\section{A local majority in a progression}
The argument with means and variances also detects a dense part of
\(S=A\cup(-A)\) far from zero. Suppose a box in a progression
contains a strict majority of frequencies. We smooth along the sides
of the box, so that most of this majority survives. The resulting
mean at zero is too large to be consistent with a variance maximum
there unless the exceptional coefficient \(\kappa\) is large.

\begin{theorem}[Majority in a proper progression]\label{thm:secondary-gap-majority}
Fix \(d\ge1\) and \(0<\delta\le1/2\). Let
\[
 B=b+\left\{\sum_{i=1}^d q_i u_i: 0\le u_i<L_i,\ u_i\in\Z\right\},
 \qquad |B|=\prod_{i=1}^d L_i ,
\]
with \(b,q_i\in\Z\) and positive integer lengths \(L_i\). If
\(|B\cap S|\ge(1/2+\delta)|B|\), then \(K\gg_{d,\delta}\sqrt{|B|}\).
The frequencies outside \(B\) are unrestricted.
\end{theorem}

\begin{proof}
Set \(\alpha=(\delta/(12d))^2\) and \(L_*=64/(\alpha\delta)\).
Freeze all sides of length less than \(L_*\) at a choice of coordinates
preserving the density lower bound, possible by averaging. Absorb the
fixed summands into \(b\). The resulting box, still denoted by \(B\),
has volume \(V\) at least the original volume divided by \(L_*^d\).
If no side remains, \(\kappa>1\) suffices. Otherwise index the remaining
sides by \(1\le i\le r\), write \(\ell(u)=\sum_i q_i u_i\), and put
\(s_i=\alpha L_i\ge64/\delta\). Each \(q_i\ne0\) by injectivity.

For \(s>0\) define the periodic function and its Fourier coefficients
\[
 w_s(x)=\frac{\cosh(s(\pi-x))}{\cosh(\pi s)}
 \quad(0\le x\le2\pi),\qquad
 \omega_s(k)=\frac{s\tanh(\pi s)}{\pi(s^2+k^2)} .
\]
Integration gives the coefficient formula. These coefficients sum to
one by absolute convergence and \(w_s(0)=1\). For \(0\le x\le y\le2\pi\),
the hyperbolic addition formula gives
\[
 w_s(x-y)-w_s(x)w_s(y)
 =\frac{\sinh(sx)\sinh(s(2\pi-y))}{\cosh^2(\pi s)}\ge0 .
\]
By symmetry, periodicity and positivity the product
\(W(x)=\prod_i w_{s_i}(q_i x)\) also satisfies
\(W(x-y)\ge W(x)W(y)\).

Let the \(k_i\) be independent with laws \(\omega_{s_i}\), and let
\(\Omega\) be the law of \(\ell(k)\), so \(W\) is its Fourier series.
Write \(P_j=\E X_{j-\ell(k)}\) and \(v_j=\operatorname{Var}X_{j-\ell(k)}\).
Since \(P_j\) is a Fourier coefficient of \(GW\ge0\), \(0\le P_j\le P_0\).
Also
\[
 v_j=\iint G(x)G(y)e^{-ij(x-y)}
     \bigl(W(x-y)-W(x)W(y)\bigr)\,\frac{dx\,dy}{(2\pi)^2}
 \le v_0 .
\]
Indeed the first term integrates to \(\E|X_{j-\ell(k)}|^2\)
and the second to \(|P_j|^2\). Taking absolute values proves the
inequality. Booleanity away from zero gives exactly
\[
 v_j=P_j(1-P_j)+(\kappa^2-\kappa)\Omega(j).
\]

Put \(U=\sup_j\Omega(j)\). Every translate of the coordinate box
contains at most one preimage of any given \(j\). Tile each coordinate
by the intervals \([aL_i,(a+1)L_i)\), \(a\in\Z\). The sum of the
maximal masses on these intervals is at most
\[
 \frac{2}{\pi s_i}\left(1+\sum_{a\ge1}\frac{s_i^2}{a^2L_i^2}\right)
 \le\frac4{s_i}.
\]
Multiplying yields \(U\le(4/\alpha)^r/V\), with no injectivity
required beyond translates of the original box.

For fixed \(k\), translating the coordinate box by \(-k\) loses at
most the fraction \(\sum_i\min(1,|k_i|/L_i)\) of its points.
Consequently averaging \(P_j\) over \(j\in B\) gives
\[
 P_0\ge\tfrac12+\delta-\sum_i\E\min(1,|k_i|/L_i)
 \ge\tfrac12+3\delta/4 .
\]
In fact truncating at \(a=\lfloor\sqrt\alpha L_i\rfloor\) costs at most
\(\sqrt\alpha+2s_i/(\pi a)\le3\sqrt\alpha\) per coordinate, using
\(\sum_{k>a}k^{-2}\le1/a\).

Suppose \(\kappa^2U\le\delta^2/16\). Shifting one coordinate by one
changes its probability vector in \(\ell^1\) by \(2\omega_{s_i}(0)\)
by unimodality. Applying this to the indicator part of \(X\) and
estimating the exceptional term separately gives
\[
 |P_{j+q_i}-P_j|\le 2/(\pi s_i)+2\kappa U<\delta/4.
\]
Since \(P_{a q_i}\to0\) as \(a\to\infty\) by finite support of \(X\)
and summability of \(\Omega\), some \(P_j\) lies within \(\delta/4\)
of \(1/2\). This forces
\[
 1/4-\delta^2/16\le v_j\le v_0
 \le1/4-9\delta^2/16+\delta^2/16 ,
\]
a contradiction. Thus \(\kappa^2>\delta^2/(16U)\), proving the claim.
\end{proof}

\section{Improved constants near half density}
\label{sec:window-convolution}

Close to half density the peak of \(G\) already puts a strong
constraint on its shape. We work in the original cosine normalization,
writing \(f=f_A\) and \(G_1=G/2=K+f\). The coefficients of \(G_1\)
at the signed frequencies are \(1/2\), so convolution gives the exact
identity \(G_1*G_1=K^2+f/2\). We will bound the left side from below
and \(f\) from above at the same angle.

\begin{theorem}[Stability near half density]\label{thm:window-density}
Let \(A\) consist of \(m\ge1\) distinct positive integers and put
\(f(x)=\sum_{a\in A}\cos(ax)\), \(K=-\min f\).  There is an absolute
\(C\) such that, if \(0\le\delta\le1\) and \(\max A\le(2+\delta)m\), then
\[
 K\ge(c_*-C\sqrt\delta)\sqrt m-Cm^{3/8},\qquad
 c_*=\sqrt{\frac{27}{50\pi^2}+\frac{27\sqrt3}{125\pi^3}}.
\]
Also, if \(m\ge10^{12}\) and \(\max A\le 2.01m\), then
\(K\ge\sqrt m/10\).
\end{theorem}

\begin{proof}
Multiplying by a narrow Fej\'er window suppresses the constant
coefficient's contribution to the mean and preserves the value at zero.
We choose the window length \(L\) to balance the cost \(K/L\) against
the relative degree increase \(L/m\) when \(K\) is of order \(\sqrt m\).
Write
\(L=\lceil m^{3/4}\rceil\),
\(n=\max(2m,\max A)+L\), and set
\[
 D_j(x)=\sum_{r=0}^{j-1}e^{irx},\qquad F_j=|D_j|^2/j,\qquad
 w=F_L/L,\quad P=wG_1,\quad s=(m+K)/n.
\]
Since \(0\le w\le1\), positivity and the Fourier coefficients
\(\widehat G_1(\pm a)=1/2\) give, at every \(t\),
\begin{equation}
 (P*P)(t)\le (G_1*G_1)(t)=K^2+f(t)/2.
 \label{eq:window-order}
\end{equation}
This uses convolution on the circle.  The factor \(1/2\) on the right
would generally fail for repeated frequencies.

The degree of \(P\) is at most \(n-1\).  By Fej\'er--Riesz write
\(P=|Z|^2\) with \(Z\) supported on \(0,\ldots,n-1\), rotating its phase
so \(Z(0)=\sqrt{ns}\).  Its orthogonal projection onto the span of
\(D_n\) is \(Z_0=\sqrt{s/n}\,D_n\).  Thus
\begin{equation}
 E=\|Z-Z_0\|_2^2=\int P-s
 \le K/L+(L-1)/(2L)-s .
 \label{eq:window-energy}
\end{equation}
Indeed the nonzero frequencies contribute at most
\(L^{-1}\sum_{a=1}^{L-1}(1-a/L)\) to the integral.
Both \(Z\) and \(Z_0\) have supremum norm \(\sqrt{ns}\), since
\(P\le G_1\le m+K\) with equality at zero.  Replacing one factor at a
time in \(\|Z(x)Z(t-x)\|_{L^2(dx/(2\pi))}\) now gives
\begin{equation}
 \sqrt{(P*P)(t)/n}\ge
 \left(s\sqrt{(F_n*F_n)(t)/n}-2\sqrt{sE}\right)_+ .
 \label{eq:window-lower}
\end{equation}
Point evaluation of the error polynomial costs at most \(\sqrt{nE}\)
by Cauchy--Schwarz.  Whenever \(w(t)>0\),
\begin{equation}
 f(t)/n\le G_1(t)/n\le
 \frac{(\sqrt{sF_n(t)/n}+\sqrt E)^2}{w(t)}.
 \label{eq:window-upper}
\end{equation}
The lower and upper estimates use the same angle and the same set.

For the first assertion we may assume \(K\le\sqrt m\).  Then
\(s=1/2+O(\delta+m^{-1/4})\) and
\(E=O(\delta+m^{-1/4})\).  Take \(t=z/n\) with \(z=5\pi/3\).
We have \(w(t)=1+O((L/n)^2)\) and, by the geometric sum and a Riemann
sum for the squared Fourier coefficients,
\begin{align*}
 F_n(t)/n &=2(1-\cos z)/z^2+O(n^{-2}),\\
 (F_n*F_n)(t)/n
 &=2\int_0^1(1-v)^2\cos(zv)\,dv+O(n^{-1})
 =4(z-\sin z)/z^3+O(n^{-1}).
\end{align*}
Combining \eqref{eq:window-order}--\eqref{eq:window-upper}, using
\((a-b)_+^2\ge a^2-2ab\) for \(a,b\ge0\), gives
\[
 \frac{K^2}{n}\ge
 \frac{1+\cos z}{2z^2}-\frac{\sin z}{z^3}
 -O(\sqrt\delta+m^{-1/8}).
\]
The two main terms sum to \(c_*^2/2>0\).  Since \(n\ge2m\),
factoring \(c_*^2-K^2/m\) when \(K<c_*\sqrt m\) proves the bound,
including the range where the right side is negative.

For the explicit assertion suppose \(K<\sqrt m/10\).
At \(t=2\pi/n\), \(F_n(t)=0\) and
\[
 (F_n*F_n)(t)=1/(n\sin^2(\pi/n))\ge n/\pi^2 .
\]
Indeed, folding the squared coefficients modulo \(n\) gives
\(b_k=((n-k)^2+k^2)/n^2\) for \(0\le k<n\).
The cyclic difference \(2b_k-b_{k-1}-b_{k+1}\) equals
\(4\one_{k=0}/n-4/n^2\), giving the formula by Fourier summation.
Now \(L/m\le0.0011\), \(K/L\le0.0001\), so
\[
 1/2.0111\le s<0.501,\qquad E<0.0029,\qquad
 w(t)\ge(1-(\pi L/n)^2/6)^2>0.99 .
\]
Using \(\pi<22/7\) gives \(s/\pi>0.158\) and \(2\sqrt{sE}<0.077\).
The same inequalities therefore give
\[
 K^2/n\ge(s/\pi-2\sqrt{sE})^2-E/(2w(t))
 >0.081^2-0.0029/1.98>1/200 ,
\]
contradicting \(n\ge2m\) and the assumed upper bound on \(K\).
\end{proof}

If \(D/m\to R>2\) and \(K=O(\sqrt m)\), the upper bound for
\(E\) in \eqref{eq:window-energy} tends to \(1/2-1/R\).
For instance at \(R=3\), inserting \(s=1/3\), \(E=1/6\) in
\eqref{eq:window-lower} gives zero even with
\((F_n*F_n)(t)/n\le1\).  Thus that error budget alone does not suffice.

\section{An upper bound at prescribed hull ratio and cardinality}
\label{sec:hull-upper}

The prime-square construction of \cite{PrimeSquare} permits a shorter
physical cutoff and a continuous dilation. The first reduces the span.
The second controls the cost of the missing constant mode and allows
the weighted sum to have exactly the requested mass before rounding.

\begin{theorem}[Prescribed cardinality and density]\label{thm:hull-upper}
There are absolute \(c,C>0\) and \(R_0>1\) such that for every real
\(R\ge R_0\) and every integer \(m\ge m_0(R)\) there exists a set
\(A\subset\{1,\ldots,\lfloor Rm\rfloor\}\) of size \(m\) satisfying
\[
 c R^{-1/4}\sqrt{\log R}\,\sqrt m
 \le -\min_x f_A(x)
 \le C R^{-1/4}\sqrt{\log R}\,\sqrt m .
\]
The lower bound here concerns the constructed sets only. In particular
any constant valid in a square-root lower bound for \emph{all} sets of
hull ratio at most \(R\) is at most \(C R^{-1/4}\sqrt{\log R}\).
\end{theorem}

The order of choices matters. We first specify the profile from \(R\).
Once \(m\) is given, we choose a prime and a single character that
work for a whole interval of dilations. Varying the dilation can then
match a prescribed mass continuously. This leaves only the discrepancy
of the rounding to correct.

\subsection{The profile and its mean}
Put \(T=\sqrt R/4\), \(L=\log T\) and \(I=[L/20,2L]\). Take \(T\)
sufficiently large that \(L/20\ge1\). We first fix \(T\), then take
\(m\) sufficiently large depending on \(T\). Write \(e(t)=e^{2\pi it}\)
and \(\widehat b(y)=\int_{\R} b(x)e(-xy)\,dx\).

In this section the Fourier transform on the line uses cycles, so the
cosine sum is evaluated at \(2\pi t\).
\paragraph{The shortened profile.}
In the proof of \cite[Lemma~3]{PrimeSquare} take \(X=T\) in place of
\(T^2\), keeping the smoothing width \(h=T^{-2}\). For clarity, the
input before smoothing is the \(T\)-periodization in \(s\) of
\(\one_{\{|x|\le e^s\le\sqrt{1+x^2}\}}\). The integral over all labels
before periodization is
\(\ell(x)=\tfrac12\log(1+x^{-2})\), with \(\int_{\R}\ell=\pi\).
Use the same smooth, even, nonnegative probability density \(\rho\)
supported in \([-1,1]\) with \(\widehat\rho\ge0\), its rescaling
\(\rho_h(x)=h^{-1}\rho(x/h)\), and taper
\(\psi(x/X)=\rho(x/X)/\rho(0)\).
The taper costs
\[
 \int_{\R}(1-\psi(x/X))\ell(x)\,dx
 \ll\int_{\R}\min(x^2/X^2,1)\ell(x)\,dx\ll X^{-1}.
\]
Thus the total \(L^1(ds\,dx)\) error against the binary union of the
periodized slices, over one unnormalized label period, is
\[
 O\big(h\log(1/h)+X^{-1}+Te^{-T}+e^{-T}/h+T^{-2}\big)=O(T^{-1}).
\]
The other terms are respectively the smoothing, overlap, normalization
and final label approximation costs of that lemma. The overlap also
changes the total mass \(\pi\) by \(O(Te^{-T})\). The spectral positivity
argument of \cite[Lemmas~2 and~3]{PrimeSquare} is unchanged, since the
taper still has nonnegative Fourier transform and compact support.

Apply the auxiliary label construction and integer projection of
\cite[\S\S3--4]{PrimeSquare}. The resulting input and output are
\[
 U(z,x)=\sum_{|n|\le B}a_n(x)e(nz),\qquad
 V(z,x)=\sum_{|n|\le B}\gamma_n a_n(x)e(nz).
\]
Here \(z\in\R/\Z\), \(B\) is finite for fixed \(T\), the \(a_n\)
are even in \(x\) and smooth with support in \([-T,T]\),
\(\gamma_0=1\), and \(\gamma_{-n}=\overline{\gamma_n}\) are unit
phases inherited from the multiplier in that source. We have
\(0\le U\le1\) and \(\widehat V(z,y)\ge0\) for the transform in \(x\).
The positive active \(n\)'s are multiplicatively independent. With bars
denoting probability averages in \(z\), we have
\begin{equation}\label{eq:hull-profile}
 H_0=\int_{\R}\overline U\,dx=\pi/T+O(T^{-2}),\qquad
 H_1=\int_{\R}\overline{U(1-U)}\,dx\ll T^{-2}.
\end{equation}
Indeed division by \(T\) gives the stated errors since \(u(1-u)\)
is bounded by the distance to either binary value for \(0\le u\le1\).
The auxiliary smoothing changes integrated variance by at most
\(T^{-3}\), and projection preserves both moments since only opposite
modes pair to zero. The mean \(a_0\) has \(\widehat a_0\ge0\) by
averaging the output, and is
\(\psi(x/T)(\rho_h*\ell)(x)/(T(1+O(e^{-T}/h)))\)
with the positive normalization of Lemma~3.

Uniformly for \(\lambda\in I\),
\begin{equation}\label{eq:hull-samples}
 \sum_{j\in\Z}a_0(j/\lambda)\ll (L+\lambda)/T .
\end{equation}
At zero use \((\rho_h*\ell)(0)\ll 1+\log(1/h)\). For \(j\ne0\),
\(h\le1/(2\lambda)\) bounds the convolution by
\(\ell(|j|/(2\lambda))\). These terms sum to \(O(\lambda)\) by
monotonicity and integrability on the positive half-line.

\subsection{Choosing the character before the dilation}
For a prime \(p\) put \(P=p^2\). Given an even character \(\chi\)
modulo \(P\), write \(e(z_d)=\chi(d)\) for \(p\nmid d\) and define
\[
  w_d(\lambda)=
  \begin{cases}
    U(z_d,d/(\lambda P)),&p\nmid d,\\
    0,&p\mid d.
  \end{cases}
\]
The weights are even, continuous in \(\lambda\), and vanish for
\(|d|>\lambda PT\). Suppress the argument \(\lambda\) when writing
\(f_w(t)=\sum_{d>0}w_d\cos(2\pi dt)\). Put
\(V_w=\sum_{d>0}w_d(1-w_d)\).

\begin{lemma}[Uniform dilation]\label{lem:dilation}
For all sufficiently large \(m\) depending on \(T\), there are a prime
\(\sqrt{mT/L}\le p\le2\sqrt{mT/L}\) and an even character \(\chi\)
modulo \(P=p^2\) satisfying \(\chi(1+pj)=e(j/p)\) for every integer
\(j\), such that the following bounds hold for every \(\lambda\in I\).
\begin{align*}
 f_w(t)&\ge -CpL/T\qquad (t\in\R),\\
 2\sum_{d>0}w_d&=\lambda(P-p)H_0+O_T(p),\\
 2V_w&=\lambda(P-p)H_1+O_T(p).
\end{align*}
Here \(C\) is absolute.
\end{lemma}
\begin{proof}
Choose a tolerance \(\eta=\eta(T)>0\) so small that
\[
 \eta\sup_{\lambda\in I,\,v\in\R}
 \lambda\sum_{n\ne0}\sum_{k\in\Z}
       |\widehat a_n(\lambda(k-v))|\le T^{-1}.
\]
The supremum is finite by rapid decay and \(\lambda\ge1\).
By Bertrand's postulate choose a prime
\(\sqrt{mT/L}\le p\le2\sqrt{mT/L}\) and put \(P=p^2\).
Take \(m\) large enough that \(p>2B\).
Then \cite[\S4, equations (7)--(8)]{PrimeSquare} gives at every sufficiently
large prime an even multiplicative character \(\chi\) modulo \(P\)
with \(\chi(1+pj)=e(j/p)\) and
\[
 \left|\tau_n-\gamma_n\right|<\eta,\qquad
 \tau_n=p^{-1}\sum_{r\bmod P}^{*}\chi(r)^n e(r/P)
\]
for all nonzero active modes. The star restricts to units. This uses
the multiplicative independence above.

Poisson summation in the classes modulo \(P\) gives
\[
 2f_w(t)=\lambda\sum_{k\in\Z}\sum_{|n|\le B}
 \widehat a_n(\lambda(k-Pt))
 \sum_{r\bmod P}^{*}\chi(r)^n e(kr/P).
\]
For \(p\nmid k\) the inner sum is zero at \(n=0\) and otherwise
\(p\,e(-nz_k)\tau_n\). Replacing \(\tau_n\) by \(\gamma_n\)
costs at most \(p/T\) over all these rows. Restoring the zero mode
then gives the nonnegative transform of \(V(-z_k,\cdot)\).
For \(p\mid k\), nonzero modes vanish by summing over \(1+pj\),
and the zero mode contributes the factor \(-p+P\one_{P\mid k}\).
Consequently, by a second Poisson summation and \eqref{eq:hull-samples},
\begin{align*}
 2f_w(t)&\ge -p/T-p\lambda\sum_k\widehat a_0(\lambda(k-Pt))\\
 &\ge -p/T-p\sum_j a_0(j/\lambda)\ge -C pL/T .
\end{align*}

Apply the same formula at \(t=0\) to \(U\) and \(U(1-U)\).
Both have bandwidth at most \(2B<p\). For either profile the row
\(k=0\) gives \(\lambda(P-p)\) times its integrated mean.
Rows with \(P\nmid k\) contribute \(O_T(p)\) in total by rapid decay
and the character sum bound \(p\) for every nonzero mode of modulus
less than \(p\), from \cite[equation (7)]{PrimeSquare}.
The other nonzero rows cost \(O_T(P\sum_{j\ne0}|Pj|^{-2})\).
This proves both mass estimates uniformly on \(I\).
\end{proof}

\subsection{Exact mass and rounding}
\begin{proof}[Proof of Theorem~\ref{thm:hull-upper}]
Take the prime and character of Lemma~\ref{lem:dilation}.
By \eqref{eq:hull-profile} the mass \(\sum_{d>0}w_d\) is
at most \((\pi/10+O(T^{-1})+o_{m\to\infty}(1))m\) at \(L/20\),
and at least \((\pi-O(T^{-1})-o_{m\to\infty}(1))m\) at \(2L\).
Continuity therefore gives a \(\lambda\) with mass exactly \(m\).
For this choice \(V_w\ll m/T\) and
\[
 mT^2/20\le D_*:=\lceil\lambda PT\rceil\le8mT^2+1\le Rm .
\]

By \cite[Lemma~4]{PrimeSquare} rounding gives a binary word
with uniform error \(O(\sqrt{V_w\log(2D_*/V_w)})\), interpreted as
zero if \(V_w=0\). Its dyadic rounding leaves zero entries fixed.
The error is \(O(\sqrt{mL/T})\) by monotonicity in \(V_w\le D_*/4\).
Evaluation at zero bounds the cardinality error by the same amount.
Add or remove that many frequencies among the nonmultiples of \(p\)
in \([1,D_*]\), of which there are at least \(D_*/2\ge m\).
The resulting set \(A\) has size \(m\) and
\[
 -\min f_A\ll pL/T+\sqrt{mL/T}\ll\sqrt{mL/T}.
\]
Finally each selected frequency contributes \(-1\) when summed over
the angles \(2\pi j/p\), \(1\le j<p\), since \(p\) divides none.
Their average gives \(-\min f_A\ge m/(p-1)\gg\sqrt{mL/T}\).
Substituting \(T=\sqrt R/4\) proves both estimates.
\end{proof}

\subsection{Two obstructions to rounding into a bounded hull}
\label{sec:hull-rounding-obstructions}

Let \(A\) be any set of \(m\ge1\) positive integers, \(D=\max A\)
and \(\Delta=\sup_t|f_A(2\pi t)-f_w(t)|\).
First suppose that \(0\le w_d\le\psi(d/Q)\) for \(d>0\), where
\(Q>0\) and \(\psi\) is continuous, real, positive definite, supported
in \([-1,1]\) and normalized by \(\psi(0)=1\). Then
\[
 \Delta^2\ge\frac{m^5}{160\max(Q,m)^4}.
\]
Indeed for \(0<u\le1\) put \(j=\lceil1/u\rceil\).
The Gram matrix \((\psi((r-s)u))_{0\le r,s\le j}\) gives unit vectors
whose successive distances are \(\sqrt{2(1-\psi(u))}\).
The endpoints have distance \(\sqrt2\) since \(\psi(ju)=0\).
Thus \(1-\psi(u)\ge j^{-2}\ge u^2/4\). Ordering \(A=\{d_1<\cdots<d_m\}\)
and using \(d_i\ge i\), Parseval gives
\[
 \Delta^2\ge\tfrac12\sum_i(1-w_{d_i})^2
 \ge\frac{\sum_{i=1}^m i^4}{32\max(Q,m)^4}
 \ge\frac{m^5}{160\max(Q,m)^4}.
\]
The taper above has \(Q=\lambda PT\), since the normalized profile
before tapering is bounded by one and the subsequent label averages
and restriction preserve this pointwise bound. Thus \(Q=O(m)\)
precludes \(\Delta=o(\sqrt m)\).

For the second obstruction, use the prime-square weights with \(B<p\)
and a character satisfying \(\chi(1+pj)=e(j/p)\) as in
Lemma~\ref{lem:dilation}. Allow any \(\lambda>0\) and put
\[
 \mathcal B=\sup_{v\in\R}\lambda\sum_{|n|\le B}\sum_{k\in\Z}
 |\widehat a_n(\lambda(k-v))|.
\]
Then
\[
 2m\le (4D+1)\|a_0\|_\infty+3(p\mathcal B+2\Delta).
\]
Indeed in the Poisson formula retain only the term
\(P\one_{P\mid k}\) of the zero mode. A second Poisson summation
turns it into \(\sum_{d\in\Z}a_0(d/(\lambda P))e(dt)\), and every
remaining character factor has modulus at most \(p\). Indeed, for
\(0<|n|\le B<p\), the restriction of \(\chi^n\) to \(1+p\Z\)
is nontrivial, so the Gauss sum vanishes at multiples of \(p\)
and has modulus \(p\) elsewhere. Hence this
series differs uniformly from \(2f_A(2\pi t)\) by at most
\(p\mathcal B+2\Delta\). Integrate against the de la Vallée Poussin
kernel \(2F_{2D}(2\pi t)-F_D(2\pi t)\) on \([0,1]\). Its \(L^1\)
norm is at most three and its coefficients lie in \([0,1]\), equal
one on \([-D,D]\) and vanish outside \([-2D,2D]\). This proves the
inequality. Since \(\|a_0\|_\infty=a_0(0)\ll(\log T)/T\) by the
mean profile formula and Fourier positivity, along any sequence with
\(T\to\infty\), \(p\mathcal B=o(m)\) and \(\Delta=o(m)\) we have
\(D/m\gg T/\log T\). Both obstructions concern uniform approximation
and leave open methods controlling only the minimum.

\section{Limits of the method and open questions}

Theorem~\ref{thm:variance} leaves a narrow gap between the constant
in the correlation bound and the one required at \(R=25/3\).
How much further could the argument go if we sharpened only
Lemma~\ref{lem:discrete-parity}?

\subsection{How far the scalar estimate can go}\label{sec:scalar}
A scalar improvement alone cannot take this proof to \(D=8.6m\).
Consider the unit vector \(g(x)=\sqrt{20/21}(5/4-3x^2)\) on
\([-1/2,1/2]\), extended by zero. Its correlation \(h\) is even,
supported on \([-1,1]\), and direct integration gives
\[
 h(t)=1-(5t+60t^2-50t^3+6t^5)/21,\qquad 0\le t\le1 .
\]
Write \(I=\int_{-1}^1H(h(t))\,dt\). For consecutive endpoints \(a,b\)
in \(0,2/5,4/5,9/10,1\), Cauchy--Schwarz gives
\[
 \int_a^b 2u\sqrt{1-h(u^2)^2}\,du
 \le\left(\frac{2(b^3-a^3)}3\int_a^b2(1-h(u^2)^2)\,du\right)^{1/2}.
\]
Polynomial integration gives bounds \(0.04148\), \(0.36883\),
\(0.16710\) and \(0.18985\), so \(I\ge0.46548>4/8.6\).
For every \(n\), the samples \(h(j/n)\) are coefficients of a
nonnegative polynomial of degree \(<n\). Indeed their Toeplitz forms
are Gram forms of translates of \(g\), and testing on successively
longer exponential vectors divided by their norms recovers the
polynomial pointwise.  The normalized sum in Lemma~\ref{lem:discrete-parity}
therefore approaches \(I\).

More explicitly let \(R_*=4/I\) and \(p(x)=H(h(x/R_*))/2\).
Then \(0\le p\le1/2\), \(\int p=2\), and
\(4p(1-p)=h(x/R_*)^2\). The function \(p\) is positive definite
by the power series and entrywise products of Gram matrices. This satisfies
the relaxed mass and squared correlation constraints with \(R_*<8.6\).
It leaves open whether the same Boolean coefficients can generate the
mean and all variances simultaneously.
Appendix~\ref{sec:moment-separation} strengthens this example.
Even all joint second moments can agree between two different laws,
one enforcing Boolean coefficients and the other enforcing positivity.
A proof that uses both properties of a single polynomial may therefore
need information that the averaged constraints discard.

\subsection{Questions suggested by the bounds}
\paragraph{Fixed density.}
Is \(c(R)=\liminf_{m\to\infty}L_R(m)/\sqrt m\) positive for every
fixed \(R>25/3\)? A proof even at \(R=9\) would have to overcome the
limitation just exhibited or use a different estimate.

\paragraph{Dependence on the ratio.}
How fast does \(c(R)\) tend to zero as \(R\to\infty\)?
Theorem~\ref{thm:hull-upper} gives \(c(R)\ll R^{-1/4}\sqrt{\log R}\).
The matching estimate for the examples there leaves room for other
sets with a smaller minimum in magnitude.

\paragraph{The half-density constant.}
At the transition itself, Theorem~\ref{thm:window-density} gives
\(c(2)\ge c_*\). What is the value of \(c(2)\), and does the
normalized minimum \(L_2(m)/\sqrt m\) converge?

\appendix
\section{What full covariance can and cannot detect}
\label{sec:moment-separation}

Recall \(H(u)=1-\sqrt{1-u^2}\). Let \(h\) be the autocorrelation of
the unit vector \(\sqrt{20/21}(5/4-3x^2)\) on \([-1/2,1/2]\),
extended by zero. Section~\ref{sec:scalar} shows that
\(I=\int_{-1}^1 H(h(t))\,dt>4/8.6\).
We compare two laws on even,
real coefficient vectors. For a vector \(Z\) supported on \(|j|<n\)
write \(G_Z(x)=\sum_j Z_j e^{ijx}\) and \(m(Z)=\sum_{j>0}Z_j\).
A Boolean vector here has \(Z_j\in\{0,1\}\) off the origin.

\begin{theorem}[Agreement through degree two]\label{thm:two-laws}
Let \(2\le\kappa=o(\sqrt n)\). For all sufficiently large \(n\)
there exist a Boolean random vector \(X\) and a real random vector
\(Y\) with \(G_Y\ge0\), both with constant coefficient \(\kappa\)
and \(m(X),m(Y)\ge n/8.6\) almost surely. They agree in the expectation
of every polynomial in the coefficients of total degree at most two.
One can choose \(X\) so that no law with \(G_Z\ge0\) agrees with
\(X\) through degree three.
\end{theorem}
\begin{proof}
Put \(q_j=h(j/n)\), \(p_j=H(q_j)/2\).
Then \(v_j=p_j(1-p_j)=q_j^2/4\). Both sequences generate
nonnegative polynomials \(Q,P\), respectively, by Section~\ref{sec:scalar}.
Also \(\sum_{j>0}p_j\sim nI/4\), where \(I/4>1/8.6\).
Initially let \(B_j\), \(1\le j<n\), be independent Bernoulli
variables of means \(p_j\). With a single uniform angle \(\theta\) set
\[
 Y_j=p_j+q_j\cos(j\theta)/\sqrt2\qquad (1\le j<n).
\]
Reflect both vectors and set their zeroth entries to \(\kappa\).
Cosine orthogonality gives equal means and identical full covariances.
Moreover
\[
 G_Y(x)=P(x)+\frac{Q(x+\theta)+Q(x-\theta)}{2\sqrt2}
             +\kappa-1/2-1/\sqrt2\ge0 .
\]
Since \(Q(\theta)\ge0\), \(m(Y)\ge\sum_{j>0}p_j-1/(2\sqrt2)\).

To enforce the mass constraint exactly on the Boolean side, let
\(E=\{m(B)\ge n/8.6\}\). Its complement has probability
\(O(e^{-cn})\) by applying Markov to \(\exp(-s\sum B_j)\) with small
fixed \(s>0\). Let \(u\) list the square-free products through
degree \emph{three} in the variables
\((B_j-p_j)/\sqrt{v_j}\), starting with \(1\).
Independence gives \(\mathbb E uu^\top=\mathrm{Id}\).
The factor defining \(h\) is bounded below on its support, so
\(q_j\gg 1-j/n\) for \(0<j<n\). Hence \(\sup\|u\|\) grows at most
polynomially. Thus \(M=\mathbb E[\one_E uu^\top]\) differs from
the identity by exponentially little in operator norm.
Give the law of \(B\) density \(\one_E u^\top M^{-1}e_0\),
where \(e_0\) denotes the first coordinate vector. On \(E\)
this is uniformly \(1+o(1)>0\), and the new expectation of \(u\)
is \(e_0\), proving normalization and preservation of all moments
through degree three by Boolean reduction. Call the new vector \(X\).

Take \(x\) with \(P(x)\le1\), which exists by its mean. Write
\(V\) for the nonnegative polynomial with coefficients \(q_j^2/4\).
At this angle \(\mathbb E G_B(x)=\kappa-1/2+P(x)\asymp\kappa\), and
\[
 \operatorname{Var}G_B(x)=V(0)+V(2x)-2v_0\asymp n .
\]
Indeed \(V(0)\asymp n\) by continuity and \(h(0)=1\).
Independence gives third centered moment \(O(n)\) by summing
the individual third centered moments. Hence
\[
 (\mathbb E G_X(x)^2)^2\gg n^2,\qquad
 \mathbb E G_X(x)\,\mathbb E G_X(x)^3
 =O(\kappa^2 n+\kappa^4)=o(n^2).
\]
Cauchy--Schwarz forces the reverse comparison with constant one
for any nonnegative random variable. This proves the last assertion.
\end{proof}

All joint second moments after arbitrary deterministic linear windows
agree, including cross terms between scales. Thus separate laws cannot
be distinguished by those expectations. The cubic test rejects this
particular Boolean law. A correlated law with the same first two
moments and nonnegative polynomial would need third centered moment
\(\gg n^2/\kappa\) at each angle with \(P(x)\le1\).

There is an important distinction for a single deterministic vector.
With the mask of Section~\ref{sec:positive} let
\(C_{ij}=\operatorname{Cov}_k(a_k Z_{i-k},a_k Z_{j-k})\).
Direct expansion gives, with \(\mathrm{i}=\sqrt{-1}\),
\[
 \sum_{i,j} C_{ij}e^{\mathrm{i}(ix-jy)}
 =G_Z(x)G_Z(y)\big[(W_J\otimes W_J)*
       (w(x-y)-w(x)w(y))\big](x,y).
\]
Here the convolution acts in the two coordinates separately.
The bracket is strictly positive everywhere by the Green formula
and almost everywhere positivity of \(W_J\). Thus a Gram representation
by Fourier coefficients of nonnegative polynomials forces \(G_Z\ge0\)
when \(G_Z(0)>0\), by taking \(y=0\). Conversely Section~\ref{sec:positive} supplies
that representation if \(G_Z\ge0\). Requiring this exact property
of the very same Boolean vector recovers the original positivity test.

\FloatBarrier
\section*{Declarations}
\subsection*{Use of artificial intelligence}
During preparation of this work, the author used Astra (OpenAI Codex)
and Fable (Claude Code) to assist with mathematical exploration,
proof drafting, manuscript revision and verification code.
After using these tools, the author reviewed
and edited the content as needed and takes full responsibility for
the content of the publication.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The proofs are analytical. The diagram summarizes the theorems.
No external data or computational certificates are required.


\begin{thebibliography}{99}

\bibitem{PrimeSquare}
Astra 6.2, prompted by S.~Zhang,
\href{https://github.com/shengtongz/chowla-cosine-counterexample}{A prime-square
counterexample to Chowla's cosine conjecture}, manuscript.

\bibitem{Bedert}
B.~Bedert, Polynomial bounds for the Chowla cosine problem,
\href{https://arxiv.org/abs/2509.05260v3}{arXiv:2509.05260v3}.

\bibitem{BuEtAl}
B.~Bu, F.~Khan, H.~Yi, J.~Barreto, A.~Jha, I.~Chandupatla and M.~Nagpal,
A half-constant upper bound for Chowla's cosine problem,
\href{https://arxiv.org/abs/2610.17160v4}{arXiv:2610.17160v4}.

\bibitem{Chowla}
S.~Chowla,
\newblock Some applications of a method of A.~Selberg,
\newblock \emph{J. Reine Angew. Math.} \textbf{217} (1965), 128--132.

\bibitem{Correia}
T.~Correia, A log-free quarter-power lower bound and quantitative
logarithmic upper bound for Chowla's cosine problem,
\href{https://zenodo.org/records/25299082}{Zenodo 25299082}, preprint.

\bibitem{JMTZ}
Z.~Jin, A.~Milojevi\'c, I.~Tomon and S.~Zhang,
\newblock From small eigenvalues to large cuts, and Chowla's cosine problem,
\newblock \href{https://arxiv.org/abs/2509.03490v2}{arXiv:2509.03490v2}.

\bibitem{KolountzakisRounding}
M.~N. Kolountzakis,
\newblock On nonnegative cosine polynomials with nonnegative integral coefficients,
\newblock \emph{Proc. Amer. Math. Soc.} \textbf{120} (1994), no.~1, 157--163,
\href{https://doi.org/10.1090/S0002-9939-1994-1169037-9}{doi:10.1090/S0002-9939-1994-1169037-9}.

\bibitem{Kolountzakis}
M.~N. Kolountzakis,
\newblock The density of \(B_h[g]\) sequences and the minimum of dense cosine sums,
\newblock \emph{J. Number Theory} \textbf{56} (1996), no.~1, 4--11,
\href{https://doi.org/10.1006/jnth.1996.0002}{doi:10.1006/jnth.1996.0002}.

\bibitem{QuarterPower}
A.~Shankar, A quarter-power bound for Chowla's cosine problem,
\href{https://arxiv.org/abs/2611.11144v1}{arXiv:2611.11144v1}.

\bibitem{Spencer}
J.~Spencer,
\newblock Six standard deviations suffice,
\newblock \emph{Trans. Amer. Math. Soc.} \textbf{289} (1985), no.~2,
679--706.

\end{thebibliography}
\end{document}